\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{mathpazo,courier,amsmath,amssymb,amsthm,enumitem,xcolor,fancyhdr,titlesec}
\usepackage[expansion=false]{microtype}
\usepackage[textwidth=449pt,top=0.94in,bottom=0.95in,headheight=23pt,headsep=14pt,footskip=29pt]{geometry}
\usepackage[hyperfootnotes=false]{hyperref}
\definecolor{ink}{HTML}{142F43}
\definecolor{accent}{HTML}{8B402C}
\definecolor{meta}{HTML}{435466}
\definecolor{rulegray}{HTML}{A4B1BA}
\hypersetup{colorlinks=true,urlcolor=accent,linkcolor=ink,citecolor=ink,bookmarksnumbered=true,pdftitle={Exact stable lotteries for monotone committee preferences},pdfauthor={Henry Eckersley},pdfsubject={Social choice theory}}
\newcommand{\smalltype}{\fontsize{9.5}{11.5}\selectfont}
\renewcommand{\headrule}{\hbox to\headwidth{\color{rulegray}\leaders\hrule height .4pt\hfill}}
\fancypagestyle{first}{\fancyhead[L]{\smalltype\color{accent}\textsc{Social choice theory}}\fancyhead[R]{\smalltype\color{meta}\textsc{December 2026}}\fancyfoot[L]{\smalltype\color{meta}\textsc{Working paper}}}
\setlist{noitemsep,topsep=3pt,leftmargin=18pt}
\renewcommand{\thesection}{\arabic{section}}
\titleformat{\section}{\color{ink}\fontsize{13}{15.5}\selectfont\bfseries}{\thesection.}{.4em}{}
\titlespacing*{\section}{0pt}{13pt plus 2pt minus 1pt}{4pt}
\titleformat{\subsection}{\color{ink}\fontsize{11.4}{14}\selectfont\bfseries}{}{0pt}{}
\newtheoremstyle{main}{7pt plus 1pt}{7pt plus 1pt}{\itshape}{0pt}{\bfseries}{.}{.5em}{}
\theoremstyle{main}\newtheorem{theorem}{Theorem}\newtheorem{lemma}[theorem]{Lemma}

\titlespacing*{\subsection}{0pt}{10pt plus 1pt minus 1pt}{3pt}
\providecommand{\tightlist}{}
\begin{document}
\thispagestyle{first}
\fontsize{10.95}{15.2}\selectfont
\abovedisplayskip=9.2pt plus 1pt minus 1pt
\belowdisplayskip=9.2pt plus 1pt minus 1pt
\abovedisplayshortskip=7pt plus 1pt
\belowdisplayshortskip=8pt plus 1pt
{\color{ink}\fontsize{21.2}{23.6}\selectfont\bfseries\raggedright Exact stable lotteries for\\monotone committee preferences\par}
\vspace{3pt}
{\color{ink}\bfseries Henry Eckersley}\enspace{\color{meta}\small Midtown High School, Atlanta}\hfill{\smalltype\href{https://orcid.org/0009-0006-7464-2307}{ORCID 0009-0006-7464-2307}}\par
\begingroup\renewcommand{\thefootnote}{}\setlength{\footnotesep}{11pt}
\renewcommand{\footnoterule}{\kern-4pt{\color{rulegray}\hrule width .23\linewidth height .4pt}\kern 4pt}
\footnotetext{\hspace*{-1.8em}\color{meta}\textit{AI-assisted research.} Henry Eckersley directed the project. ChatGPT generated candidate proofs, manuscript drafts and verification code. Claude was used to check the argument, edit the text and add references.}
\endgroup
\vspace{5pt}
\textbf{Abstract.} If a group proposes projects costing one tenth of the budget, can a lottery over affordable committees keep the expected share of voters who prefer the proposal below one tenth? For monotone preferences and positive subadditive costs, we prove that a single lottery meets the corresponding strict bound for every nonempty set of projects proposed before the draw. With unit costs and integer budget \(K\), the sharp worst-case factor is \(K/(K+1)\). The proof groups challengers by price and introduces the prices one at a time, using a measure on \([0,1]\) to compare two generating polynomials at each step.

\section{Statement}\label{sec:1}

There are finitely many projects and \(n\ge1\) voters. A committee is a set of projects. Each voter has a weak order on committees and weakly prefers any committee to its subsets. The share of voters who strictly prefer a challenger \(T\) to a committee \(S\) is \[
D(T,S)=\frac1n\big|\{v:T\succ_v S\}\big|.
\] Let the budget be \(B>0\). The cost function \(c\) is zero on the empty set, positive on nonempty sets, and satisfies \(c(U\cup V)\le c(U)+c(V)\). This includes arbitrary positive additive costs.

\begin{theorem}\label{thm:main} There is a lottery \(\mathcal L\) supported on committees of cost at most \(B\) such that for every nonempty committee \(T\), \[
\mathbb E_{S\sim\mathcal L}D(T,S)<\frac{c(T)}{B}.
\] More precisely, let \(\mathcal A\) be the set of nonempty committees within the budget, which we call feasible. If \(\mathcal A\) is nonempty, put \[
b=\min\left\{u>B\ \middle|\ u=\sum_{T\in\mathcal A}m_T c(T),\quad m_T\in\mathbb Z_{\ge0}\right\}.\tag{1}\label{eq:1}
\] Thus \(b\) is the least attainable sum strictly exceeding \(B\). The lottery can then be chosen so that it also satisfies \(\mathbb E D(T,S)<c(T)/b\) for every \(T\in\mathcal A\).
\end{theorem}

The minimum in \eqref{eq:1} exists because the smallest price is positive, so only finitely many sums lie below any fixed bound, and repeating any one price gives a sum above \(B\). If \(\mathcal A\) is empty, the empty committee suffices. Challengers with cost greater than \(B\) satisfy the first bound automatically, since its right side then exceeds one.

\textbf{Previous work.} Cheng, Jiang, Munagala and Wang \cite{CJMW} introduced stable lotteries over committees and proved that they exist when voters approve candidates or rank them. Jiang, Munagala and Wang \cite[Definition 4, Theorems 2--3 and Appendix B]{JMW} proved that lotteries stable up to a factor of two exist for all monotone preferences, and that exactly stable ones exist for unit costs at budgets 1, 2 and 3. They conjectured that the exact result extends to every budget. Theorem~\ref{thm:main} would settle this conjecture. Charikar, Ramakrishnan, Tan and Wang \cite{CRTW} use the ranking case to design voting rules with low metric distortion.

The lottery must work against every challenger fixed before the draw. Once a committee has been drawn, it can still face a successful challenge.

\section{A distribution over packs}\label{sec:2}

Fix any probability distribution on \(\mathcal A\). Group its support by distinct costs \(d_1<\cdots<d_g\), with respective masses \(a_i>0\) and mean cost \(M=\sum_i d_i a_i\). A pack is a vector \(k\) of nonnegative integers, and its cost is \(\sum_i d_i k_i\). For a distribution on packs let \(F(x)=\mathbb E\prod_i x_i^{k_i}\).

\begin{lemma}\label{lem:pack} For any positive masses \(a_i\) and distinct positive prices \(d_i\), with \(b>\max_i d_i\), there is a distribution on packs of cost strictly less than \(b\) with \(F(\mathbf0)=0\), and a polynomial \(P\) satisfying \[
\partial_iP(x)\ge a_i F(x)\quad(x\in[0,1]^g),\qquad
P(\mathbf1)-P(\mathbf0)\le M/b .\tag{2}\label{eq:2}
\]
\end{lemma}

\begin{proof}[Proof of Theorem~\ref{thm:main} from Lemma~\ref{lem:pack}] Draw a pack, then independently sample \(k_i\) committees with replacement in class \(i\) from the conditional distribution there. The response is their union \(S\). By subadditivity its cost is at most the pack cost, hence at most \(B\) by \eqref{eq:1}.

Fix a voter. Break ties arbitrarily and list the supported challengers from worst to best. Starting at \(\mathbf0\), for each challenger of class \(i\) increase \(x_i\) by its conditional probability in that class. This gives a piecewise linear path to \(\mathbf1\). At the start of a segment, \(F(x)\) is the probability that all draws rank earlier. A segment of length \(\Delta x_i\) has unconditional challenger probability \(a_i\Delta x_i\). By monotonicity, if the voter strictly prefers the current challenger to the union, every draw must rank earlier.

The probability of a strict objection, averaging over an independent challenger and the responding pack, is therefore bounded by the left endpoint sum for the integral \[
\int F(x)\sum_i a_i\,dx_i \ \le\ \int dP\ \le\ M/b .
\] The left sum is strictly smaller than the integral because \(F\) is continuous and nondecreasing along the path, starts at zero, and ends at one, so it increases strictly on at least one segment of positive length.

Now average over voters. Against each challenger distribution there is a response giving strictly negative mean payoff for \(D(T,S)-c(T)/b\). The minimum over pure responses is continuous in the challenger distribution, since there are finitely many responses. Its maximum on the compact simplex is attained and is strictly negative. Finite minimax gives a single responding lottery with strictly negative payoff against every feasible challenger, as required.
\end{proof}

\section{The two polynomials}\label{sec:3}

We build \(F_s\) for each remaining capacity \(s\), together with an auxiliary polynomial \(G_s\) that will supply the potential \(P\) in \eqref{eq:2}. The rates below are chosen so that the errors in the gradient inequalities obey a triangular system.

Use the finite set of thresholds \[
\mathcal S=\left\{s>0\ \middle|\ s=b-\sum_i k_i d_i,\quad k_i\in\mathbb Z_{\ge0}\right\}.
\] Subtracting any price from a threshold gives another threshold whenever the difference is positive. Define \(G_t=1\) for nonpositive arguments.

At the first price \(d_1\), write \(k=\lceil s/d_1\rceil\) and set \[
F_s=x_1^{k-1},\qquad G_s=1-\frac{s}{d_1 k}(1-x_1^k).
\] Process the remaining prices in increasing order. If \(M_0\) is the cost mass already processed, introduce price \(d\) of mass \(a\) and coordinate \(y\) by evolving from the preceding values for time \(\log(1+da/M_0)\) according to \[
\begin{aligned}
\dot F_s&=(s/d-1)_+(yF_{s-d}-F_s),\\
\dot G_s&=(s/d)(yG_{s-d}-G_s)+(1-s/d)_+(1-G_s).
\end{aligned}\tag{3}\label{eq:3}
\] Here \(r_+=\max(r,0)\). A term with a zero multiplier is omitted. In particular \(F_s\) is fixed for \(s\le d\). Integrating with an exponential factor, starting at the smallest thresholds, shows that these finite triangular equations have polynomial solutions with nonnegative coefficients. Their value at all ones is one. Every monomial of \(F_s\) has cost strictly below \(s\), since each new draw requires \(s>d\) and leaves threshold \(s-d\). The constant coefficient of \(F_b\) starts at zero and stays zero.

Sections~\ref{sec:4}--\ref{sec:7} prove that throughout each insertion we have \[
F_s\le G_{s-d}.\tag{4}\label{eq:4}
\]

To recover the gradient inequalities from \eqref{eq:4}, let \(M_\tau=M_0e^\tau\), let the new mass at time \(\tau\) be \((M_\tau-M_0)/d\), and set \(P_s=M_\tau G_s/s\). At the first price use \(M_0=d_1a_1\) for this potential, giving \(\partial_1P_s=a_1 F_s\). During an insertion, \[
\dot P_s=-(s/d-1)_+P_s+(M_\tau/d)yG_{s-d}+(M_\tau/s)(1-s/d)_+ .
\] For each coordinate already introduced let \(E_s=\partial_iP_s-a_iF_s\), using its current mass. Differentiating shows \[
\dot E_s=(s/d-1)_+(yE_{s-d}-E_s)
          +\mathbf1_{\{i\text{ new}\}}(M_\tau/d)(G_{s-d}-F_s).\tag{5}\label{eq:5}
\] For \(s>d\) the term involving a lower derivative uses \((M_\tau/d)\partial_i G_{s-d}=(s/d-1)\partial_i P_{s-d}\). For \(s\le d\) that derivative vanishes. In the new coordinate the source includes the derivative of \(y\) and the change of its mass at rate \(M_\tau/d\).

The new error starts at zero. By \eqref{eq:4} the source is nonnegative, so scalar integration in ascending threshold order preserves all the inequalities \(E_s\ge0\). At the end take \(F=F_b\) and \(P=P_b\). Since \(0\le G_b\le1\), this proves \eqref{eq:2} conditional on \eqref{eq:4}.

\section{A measure that compares all thresholds}\label{sec:4}

To prove \eqref{eq:4}, fix the rank coordinates arbitrarily in \([0,1]\). The auxiliary measure used below may depend on them. The pack distribution, already defined by the coefficients in \eqref{eq:3}, is independent of this choice.

Work in units of the current price, so the price is 1 and the threshold set is divided by that price. We keep the names \(s,t,F_s,G_t\) in these units. Let \(\mu\) be a nonnegative measure on \([0,1]\) of mass \(m\le1\). For \(0<z\le1\) write \[
T_z(x)=z+(1-z)x,\qquad H_r(z)=\int T_z(x)^r\,d\mu(x).
\] At \(z=0\) use only nonnegative exponents and take \(0^0=1\). The parameter \(z\) will describe how far the points of the measure move toward one.

We call a measure a certificate if it satisfies \eqref{eq:6} and \eqref{eq:8} below. The first requirements are the moment bounds \[
F_s\le H_{s-1}(0)\quad(s>1),\qquad G_t\ge H_t(0)\quad(t>0).\tag{6}\label{eq:6}
\] They give \eqref{eq:4} immediately, where for \(s\le1\) we use \(F_s\le1\). To preserve the bounds when the price changes, we also maintain a second condition. Put \[
C(z)=\max\left(\{0\}\cup
      \{z^{1-s}(F_s-H_{s-1}(z)):0<s\le1\}\right).\tag{7}\label{eq:7}
\] All indices of \(F,G\) here and below range over the current finite threshold set. We require \[
H_t(z)+z^t C(z)\le z+(1-z)G_t
\qquad(0<z\le1,\ t>0).\tag{8}\label{eq:8}
\] The function \(C\) specifies how much extra mass we will use for small thresholds when the original points have moved by \(T_z\). Mass added in \([0,z]\) contributes at least \(z^{s-1}\) per unit to a moment with \(s\le1\), and at most \(z^t\) to a positive moment, so the same mass can satisfy both \eqref{eq:7} and \eqref{eq:8}.

These definitions have three consequences.

\begin{itemize}
\tightlist
\item
  \(C\) is continuous on \((0,1]\) and nondecreasing. For \(s\le1\), \(H_{s-1}(z)\) is nonincreasing, so the positive part of each expression in \eqref{eq:7} is nondecreasing.
\item
  \(C(z)\le1-m\), since \(H_{s-1}(z)\ge m\) for \(s\le1\).
\item
  For \(t\ge1\), \eqref{eq:8} follows from \eqref{eq:6}. Convexity gives \(T_z(x)^t\le z+(1-z)x^t\), and \(z^t C(z)\le z(1-m)\).
\end{itemize}

At the first price take \(\mu\) to be a unit atom at \(x_1\). In these units \(k=\lceil s\rceil\). The upper bound for \(F_s\) in \eqref{eq:6} follows from \(k-1\ge s-1\), and the lower bound for \(G_t\) follows by weighted arithmetic-geometric mean with weights \(t/\lceil t\rceil\) and \(1-t/\lceil t\rceil\). Here \(C=0\) because \(m=1\). For \(0<t\le1\), \(G_t=1-t+tx_1\) and \(T_z(x_1)^t\le1-t+tT_z(x_1)\) by concavity. Thus \eqref{eq:8} holds.

\section{Inserting a price with coordinate one}\label{sec:5}

Keep the price normalized to 1. Start from any state satisfying \eqref{eq:6}--\eqref{eq:8} and take \(y=1\) in \eqref{eq:3}. Denote the initial functions by \(F_s^0,G_t^0\) and use \(H,C,\mu\) for the initial measure and its quantities. For time \(\tau>0\) write \(u=1-e^{-\tau}\). For \(s,t\le1\) the equations give \[
F_s(\tau)=F_s^0,\qquad G_t(\tau)=u+(1-u)G_t^0 .\tag{9}\label{eq:9}
\]

\textbf{Construction.} Move every original point \(x\) to \(T_u(x)\). By time \(\tau\), add a total mass \(C(1-e^{-\tau})\), with each increment starting at zero. A point introduced at time \(\sigma\le\tau\) is now at \(1-e^{-(\tau-\sigma)}\). Thus all the introduced mass lies in \([0,u]\).

Formally, take a measure \(\lambda\) on \([0,\infty)\) with \(\lambda([0,\tau])=C(1-e^{-\tau})\) for \(\tau>0\), allowing an atom of size \(C(0+)\) at zero. Monotonicity and continuity give such a measure. The new measure \(\mu_\tau\) is the sum of the transported original measure and the image of \(\lambda|_{[0,\tau]}\) under the indicated map. Its total mass is \(m+C(u)\le1\).

\textbf{Moment bounds.} Write \(J_r(\tau)=\int x^r\,d\mu_\tau(x)\). For \(r>0\) we have \[
J_r(\tau)=e^{-r\tau}H_r(0)
   +\int_0^\tau r e^{-r(\tau-v)}J_{r-1}(v)\,dv .\tag{10}\label{eq:10}
\] To see this, note that each point moves according to \(\dot x=1-x\), so its \(r\)th power has derivative \(r(x^{r-1}-x^r)\). A newly introduced point has initial positive power zero. Integrate the scalar equation for each point from its start time, then interchange nonnegative integrals. When \(0<r<1\), the singularity at the start is integrable, of order \((v-\sigma)^{r-1}\). The lower moment can be read as an extended nonnegative integral. Formula \eqref{eq:10} itself shows that it is finite at almost every time, and its values at individual start times do not affect the integral.

For \(0<s\le1\), the definition \eqref{eq:7} and the location of the added mass in \([0,u]\) give \[
J_{s-1}(\tau)\ge H_{s-1}(u)+u^{s-1}C(u)\ge F_s^0 .
\] For \(0<t\le1\) we have \[
J_t(\tau)\le H_t(u)+u^t C(u)\le G_t(\tau)
\] by \eqref{eq:8} and \eqref{eq:9}. For \(s>1\), \eqref{eq:10} with \(r=s-1\) has the same integral kernel as the equation for \(F_s\), with lower input \(J_{s-2}\) in place of \(F_{s-1}\). For \(t>1\), \eqref{eq:10} with \(r=t\) has the same kernel as the equation for \(G_t\). Starting with the small thresholds just handled, induction and the initial bounds \eqref{eq:6} give \(F_s(\tau)\le J_{s-1}(\tau)\) for \(s>1\) and \(G_t(\tau)\ge J_t(\tau)\) for all \(t>0\).

\textbf{The extra condition persists.} Let \(\widetilde H,\widetilde C\) be computed from the state at time \(\tau\). For a new parameter \(z\in(0,1]\) write \(v=z+(1-z)u\). We have \(T_z\circ T_u=T_v\). All previously introduced points are sent to \([z,v]\). Hence for \(0<s\le1\), \[
\widetilde H_{s-1}(z)\ge H_{s-1}(v)+v^{s-1}C(u).
\] Using \eqref{eq:7} and \eqref{eq:9} gives \[
z^{1-s}\big(F_s(\tau)-\widetilde H_{s-1}(z)\big)
\le (z/v)^{1-s}\big(C(v)-C(u)\big)\le C(v)-C(u).
\] The right side is nonnegative, so \(\widetilde C(z)\le C(v)-C(u)\). For \(0<t\le1\) it follows that \[
\begin{aligned}
\widetilde H_t(z)+z^t\widetilde C(z)
&\le H_t(v)+v^t C(u)+z^t(C(v)-C(u))\\
&\le H_t(v)+v^t C(v)\\
&\le v+(1-v)G_t^0=z+(1-z)G_t(\tau).
\end{aligned}
\] Larger \(t\) are automatic by Section~\ref{sec:4}. This proves preservation at coordinate one.

\section{Coordinates below one}\label{sec:6}

\textbf{Coordinate zero.} Put \(p=e^{-\tau}\). At \(y=0\) in \eqref{eq:3}, \(F_s\) is multiplied by \(p^{(s-1)_+}\), and \(G_t\) by \(p^t\) for \(t\ge1\). At \(0<t\le1\) the new value is \(pG_t+(1-p)(1-t)\). Move \(x\) to \(px\) in the measure. This preserves \eqref{eq:6}, since \[
pG_t+(1-p)(1-t)\ge p^t G_t\qquad (0<t\le1)
\] by \(G_t\le1\) and \(p^t\le1-t+tp\).

For \eqref{eq:8} set \(R=z+(1-z)p\) and \(v=z/R\). Since \(T_z(px)=R T_v(x)\) we have \(\widetilde H_r(z)=R^r H_r(v)\). For \(s\le1\), \[
z^{1-s}(F_s-\widetilde H_{s-1}(z))
=z^{1-s}F_s-v^{1-s}H_{s-1}(v)\le C(v).
\] Thus \(\widetilde C(z)\le C(v)\). For \(0<t\le1\) we obtain \[
\begin{aligned}
\widetilde H_t(z)+z^t\widetilde C(z)
 &\le R^t[v+(1-v)G_t]\\
 &\le z+(1-z)pG_t+(1-R)(1-t)\\
 &=z+(1-z)[pG_t+(1-p)(1-t)] .
\end{aligned}
\] The second inequality uses \(R^t-R\le(1-R)(1-t)\) and the fact that the bracket on the first line is at most one.

\textbf{General coordinate.} For \(0\le y\le1\) and time \(\tau\), set \[
p=e^{-\tau},\quad R=p+(1-p)y,\quad w=\log(R/p).
\] From the same initial state, run coordinate one for time \(w\), then coordinate zero for time \(-\log R\). Sections~\ref{sec:5} and~\ref{sec:6} supply a measure for the resulting pair. If \(F_s^*,G_t^*\) are the values after the first part, the pair after both parts is \[
\widehat F_s=R^{(s-1)_+}F_s^*,\qquad
\widehat G_t=
\begin{cases}
R^t G_t^*,&t\ge1,\\
R G_t^*+(1-R)(1-t),&0<t<1.
\end{cases}
\] We claim \(F_s(\tau)\le\widehat F_s\) and \(G_t(\tau)\ge\widehat G_t\) for the actual insertion. For \(s\le1\) and \(t\le1\) these are equalities by the explicit scalar solutions. For \(s>1\), differentiation using \(R'=y-R\), \(w'=y/R\) gives \[
\dot{\widehat F}_s=(s-1)(yR^{s-2}F_{s-1}^*-\widehat F_s)
\ge (s-1)(y\widehat F_{s-1}-\widehat F_s).
\] For \(t>1\) it gives \[
\dot{\widehat G}_t=t(yR^{t-1}G_{t-1}^*-\widehat G_t)
\le t(y\widehat G_{t-1}-\widehat G_t).
\] The last step uses the coordinate-zero inequality above when \(0<t-1<1\). Comparing from the lowest thresholds upward proves the claim. Smaller \(F\) and larger \(G\) preserve the certificate, since \eqref{eq:7} can only decrease. Thus \eqref{eq:6}--\eqref{eq:8} hold at every time for every \(y\).

\section{Changing the price scale}\label{sec:7}

When the price rises from 1, the measure must change scale. We show that a state certified at price 1 remains certified at any price \(D>1\), without changing its polynomials. In this section indices \(s,t\) are in the old units, so the new exponents use \(s/D,t/D\).

Give each point \(x\) weight \(x^{D-1}\) times its old weight and send it to \(x^D\). In integral notation the new measure satisfies \[
\int f\,d\mu'=\int x^{D-1}f(x^D)\,d\mu(x).
\] Its mass is at most one. The new upper moment for \(F_s\) at \(s>D\) equals \(\int x^{s-1}d\mu\), and the lower one for \(G_t\) is \(\int x^{D-1+t}d\mu\le\int x^t d\mu\). This proves \eqref{eq:6} in the new units.

\textbf{A scalar inequality.} Write the new test parameter as \(z^D\) with \(0<z\le1\), and put \[
R=(z^D+(1-z^D)x^D)^{1/D},\qquad S=z+(1-z)x.
\] Then \(x\le R\le S\). For the second inequality, the function \(R\) of \(x\) is convex by the triangle inequality for the \(\ell_D\) norm and has endpoint values \(z,1\).

For \(0<t\le D\) and \(0\le k\le D-1\), \[
x^{D-1}R^t[1-(z/R)^k]\le(1-z^k)x^t.\tag{11}\label{eq:11}
\] To prove this, put \(v=x/R\). The identity \[
R^k=z^k[1-(1-z^D)v^D]^{-k/D}
\] shows that \(R^k\) is convex as a function of \(v^D\) with endpoint values \(z^k,1\). Thus \(R^k-z^k\le (1-z^k)v^D\). For \(x>0\), the left side of \eqref{eq:11} divided by \(x^t\) is therefore at most \[
(1-z^k)v^{2D-1-t}R^{D-1-k}\le1-z^k .
\] Both exponents are nonnegative. At \(x=0\) the claim holds directly.

\textbf{Transferring \eqref{eq:8}.} It suffices to take \(0<t\le D\). Expand the maximum in \eqref{eq:7}. We check the zero term first, then the term for each \(s\le D\). For the zero term split off \eqref{eq:11} at \(k=D-1\) to get \[
x^{D-1}R^t\le(1-z^{D-1})x^t+z^{D-1}S^t .
\] Here the remaining term is \(z^{D-1}(x/R)^{D-1}R^t\le z^{D-1}S^t\). Integrating and using the old \eqref{eq:6} and \eqref{eq:8} bounds the result by \[
(1-z^{D-1})G_t+z^{D-1}[z+(1-z)G_t]
=z^D+(1-z^D)G_t .\tag{12}\label{eq:12}
\]

For the term of a given \(s\le D\), put \(e=D+t-s>0\). By \eqref{eq:7}, on expanding the two new moments, the corresponding left side is \[
z^e F_s+\int x^{D-1}R^t[1-(z/R)^e]\,d\mu(x).\tag{13}\label{eq:13}
\] If \(e\le D-1\), then \(s-1\ge t\), so \(F_s\le H_{s-1}(0)\le G_t\). Applying \eqref{eq:11} at \(k=e\) bounds \eqref{eq:13} by \(G_t\), enough for \eqref{eq:12}.

If \(e>D-1\), write \(\ell=e-(D-1)=1+t-s>0\). Use \[
1-(z/R)^e=1-(z/R)^{D-1}+(z/R)^{D-1}[1-(z/R)^{\ell}].
\] By \eqref{eq:11} and monotonicity of \(r^t[1-(z/r)^{\ell}]\) on \([z,1]\), \eqref{eq:13} is at most \[
(1-z^{D-1})G_t+z^{D-1}\left[H_t(z)+z^{\ell}(F_s-H_{s-1}(z))\right].
\] For \(s\le1\), the bracket is at most \(H_t(z)+z^t C(z)\) by \eqref{eq:7}. For \(s>1\), \(F_s\le H_{s-1}(0)\le H_{s-1}(z)\), so the bracket is at most \(H_t(z)\). In either case \eqref{eq:8} gives \eqref{eq:12}. This proves the transfer.

Starting at the first price, alternate this change of scale with the insertions of Sections~\ref{sec:5} and~\ref{sec:6}. There is no restriction on the number or ratios of the prices. The moment bounds give \eqref{eq:4} throughout. Equation \eqref{eq:5} now proves Lemma~\ref{lem:pack}, completing the proof of Theorem~\ref{thm:main}.

\section{Consequences and implementation}\label{sec:8}

\textbf{Sharpness.} For unit project costs and integer budget \(K\ge1\) with at least one project, \eqref{eq:1} gives \(b=K+1\). Define the factor of a lottery to be the maximum of \(K\mathbb E D(T,S)/c(T)\) over nonempty feasible \(T\). The supremum over instances of the best achievable factor is exactly \(K/(K+1)\).

For the lower bound take \(N>K\) projects and one voter for each permutation, caring only about the best selected project, with the empty set last. Against a fixed committee of size \(j\le K\), a uniform singleton challenger lies outside with probability \((N-j)/N\) and then wins with frequency \(1/(j+1)\). Against any lottery the average singleton objection is therefore at least \((N-K)/(N(K+1))\). Some singleton meets that average. Multiply by \(K\) and let \(N\) grow. The upper bound is Theorem~\ref{thm:main}. Letting \(K\) grow also shows that the universal factor one cannot be improved.

\textbf{Several budgets.} Following the normalization in \cite[Section 4]{JMW}, suppose that each nonempty committee uses a positive amount of at least one of finitely many resources, with nonnegative subadditive usages \(c_j\) and positive budgets \(B_j\). Take \(B=1\) and \(c(T)=\max_j c_j(T)/B_j\). This function is subadditive. Theorem~\ref{thm:main} gives a lottery respecting every budget in every draw, with expected objection to \(T\) strictly less than its largest proportional resource use.

\textbf{Sampling a response.} For a fixed challenger distribution, one can sample the pack in Section~\ref{sec:2} without computing the measure. Start at threshold \(s=b\) and visit classes from \(g\) down to 2. For class \(i\), use a fresh time allowance \[
\log\left(1+\frac{d_i a_i}{\sum_{j<i}d_j a_j}\right).
\] While \(s>d_i\), sample an exponential waiting time of rate \(s/d_i-1\). If it exceeds the remaining allowance, go to the next class. Otherwise subtract the time, add one draw of class \(i\), reduce \(s\) by \(d_i\), and repeat with the new rate. At class 1 add \(\lceil s/d_1\rceil-1\) draws. Conditioning on the first waiting time gives the integral solution for \(F_s\) in \eqref{eq:3}. Thus this procedure samples the response to one challenger distribution. The single lottery of Theorem~\ref{thm:main}, which works against every challenger, comes from minimax. The finite game can be solved by linear programming but may have exponentially many strategies.

\section*{Appendix. Two ways to check the construction}\addcontentsline{toc}{section}{Appendix. Two ways to check the construction}

\subsection*{Why the extra mass is needed}

Start with price 1 at rank coordinate \(1/2\), then insert price 2 at coordinate one. Take an integer threshold \(b\ge3\). In units of the second price the thresholds include \(1/2\), 1 and \(3/2\). The price change in Section~\ref{sec:7} sends the original unit atom at \(1/2\) to an atom of mass \(1/2\) at \(1/4\). Consequently \[
F^0_{1/2}=1,\qquad F^0_1=1/2,\qquad
H_{-1/2}(z)=\frac{1}{\sqrt{1+3z}},\qquad
C(z)=\sqrt z\left(1-\frac{1}{\sqrt{1+3z}}\right).
\] At \(u=1-e^{-\tau}=3/4\), \eqref{eq:3} gives \(F_{3/2}=1-\tfrac34\sqrt{1-u}=5/8\). Moving only the original atom would give a moment of order \(1/2\) equal to \(\sqrt{13}/8\), too small for \eqref{eq:6}. The mass introduced in Section~\ref{sec:5} supplies the lower input \(J_{-1/2}\ge1\) needed in \eqref{eq:10}. Its total contribution to positive moments stays within \eqref{eq:8}, which is why the same function \(C\) appears in both inequalities.

\subsection*{An exact finite test with eight prices}

The supplemental program is \texttt{exact\_stable\_check.py}. Its default tests use only the Python standard library and run with \texttt{python3\ exact\_stable\_check.py}. The flag \texttt{-\/-numeric} additionally requires NumPy and SciPy. No computation is used in the proof.

Take \(b=25\), prices \((2,3,5,7,11,13,17,19)\), and two equally likely challengers within each class. Start with unnormalized mass \(a_1=1\). At price \(d_i\) for \(i>1\), set \(q_i=1-1/d_i^2\) and choose \(a_i\) so that \[
p_i=\frac{\sum_{j<i}a_jd_j}{\sum_{j\le i}a_jd_j}=q_i^{d_i}.
\] For the sampler of Section~\ref{sec:8} at remaining threshold \(s\) and price \(d=d_i\), the chance of \(j\) draws in the class for \(0\le j<\lceil s/d\rceil-1\) is \[
\binom{s/d-1}{j}(1-p_i)^j q_i^{s-d-jd}.
\] This follows by substitution in the forward equations of the counting process with successive rates \((s/d-1-j)_+\). The final possible count gets all remaining probability. The sampler therefore gives rational probabilities on 85 packs.

For each vector \(r\in\{0,1,2\}^8\) of counts already passed in a voter order, adding class \(i\) earns \((a_i/2)F_b(r/2)\). Maximizing the sum by backward induction over 6,561 states checks all \(16!/(2!)^8\) price orders. With best-selected-project preferences on these 16 objects, the left sum equals the actual objection. After normalizing the masses the maximum is approximately \(0.115965\), strictly below \(0.134923\) for the normalized mean cost divided by 25. The strict comparison in the program uses rational arithmetic.

The default test also checks \eqref{eq:11} using rational bounds on roots. Numerical mode separately checks transport of the measure, the scalar estimates in Section~\ref{sec:7}, and the original differential equations and their coordinate derivatives.

\end{document}